\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,array}
\usepackage[margin=27mm,headheight=14pt]{geometry}
\usepackage{microtype,xcolor,hyperref}
\definecolor{ink}{HTML}{174956}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={Congruent numbers in three residue classes under weak BSD in Lean 4},
  pdfauthor={Jacob Sussman}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\id}[1]{{\small\texttt{#1}}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\finrank}{\operatorname{finrank}}
\title{Congruent numbers in three residue classes\\under weak BSD in Lean 4}
\author{Jacob Sussman}
\date{December 20, 2026}
\begin{document}
\maketitle

\begin{abstract}
Let $n$ be a positive squarefree integer congruent to $5$, $6$ or $7$ modulo $8$. We formalize in Lean 4 the implication from weak Birch--Swinnerton-Dyer (BSD) for $E_n\colon y^2=x^3-n^2x$ to the existence of a rational right triangle of area $n$. We identify Gaussian integer sums with the coefficients of Mathlib's Hasse--Weil series, including the factor at $2$. Finite Fourier transforms and Poisson summation give a theta transformation with sign $-1$. The Mellin transform then gives an entire function vanishing at $1$. Agreement with the BSD witness on a common half-plane suffices to transfer the order of vanishing. Weak BSD for the given curve remains an explicit hypothesis.
\end{abstract}

\section{What the theorem assumes}
A natural number $n$ is congruent if there are $a,b,c\in\Q$, all strictly positive, with
\begin{equation}\label{eq:area}
a^2+b^2=c^2,\qquad ab/2=n.
\end{equation}
These are the two equalities in \id{IsCongruentNumber}, with $n$ cast to $\Q$. Write $E_n$ for the Weierstrass model $y^2=x^3-n^2x$ over $\Q$. Its coefficients in order are $(0,0,0,-n^2,0)$. For $n>0$ its discriminant $64n^6$ is nonzero.

\begin{theorem}[Conditional congruence]\label{thm:main}
Let $n\in\mathbb{N}$ satisfy $0<n$, $\operatorname{Squarefree}(n)$ and $n\bmod 8\in\{5,6,7\}$. Suppose there exists a meromorphic function $L\colon\C\to\C$ satisfying both
\begin{equation}\label{eq:bsd}
L(s)=E_n.\mathrm{LSeries}(s)\quad(\operatorname{Re}s>3/2),\qquad \ord_1 L=\finrank_{\Z} E_n(\Q).
\end{equation}
Then $n$ is congruent in the sense of \eqref{eq:area}.
\end{theorem}

Here squarefree means that $d^2\mid n$ implies $d$ is a unit in $\mathbb N$. In \eqref{eq:bsd}, the first condition together with meromorphicity is \id{HasseWeil.HasMeromorphicContinuation}. The order is \id{meromorphicOrderAt} in $\Z\cup\{+\infty\}$. Lean coerces the natural number \id{Module.finrank} of the point group into this ordered type. Together these conditions on a single witness define \id{WeakBSD} in the namespace \id{WeierstrassCurve.Affine.NumberField}.

The declaration \id{congruent\_of\_mod\_eight\_of\_weakBSD} in namespace \id{CongruentNumbers} takes this assertion as its final argument, \id{hbsd}. All results about the coefficients and the theta transformation below are independent of that argument.

\newpage
\section{Historical context}

\subsection{Tenth-century tables and squares in arithmetic progression}
Tenth-century Arabic tables record small congruent numbers including $5$ and $6$ \cite{Conrad}, and nineteenth-century scholarship by Woepcke \cite{Woepcke} drew attention to the early Arabic manuscript tradition on rational right triangles. The link to three rational squares in arithmetic progression is elementary: for a rational right triangle $(a,b,c)$ satisfying \eqref{eq:area}, setting $x=c/2$ gives
\[
(c/2)^2\pm n=((a\pm b)/2)^2.
\]
Conversely, if $u^2,x^2,v^2$ are rational squares with common difference $n>0$, taking nonnegative square roots $u,x,v\ge 0$ produces positive rational sides $a=v-u$, $b=v+u$, $c=2x$ with $a^2+b^2=c^2$ and $ab/2=n$. For example, $n=6$ arises from $(3,4,5)$ with $x=5/2$, and $n=5$ arises from $x=41/12$ with sides $(3/2,20/3,41/6)$.

\subsection{Fibonacci (1225) and Fermat's infinite descent (1640)}
In his \emph{Liber Quadratorum} (\emph{The Book of Squares}, 1225; English translation by Sigler \cite{Fibonacci}), Leonardo of Pisa (Fibonacci) studied squares in arithmetic progression, gave explicit rational solutions for $n=5$ and $n=7$ (the latter corresponding to the triangle $(35/12,24/5,337/60)$), and asserted that no square can be a congruent number. Pierre de Fermat proved this assertion around 1640 by his method of infinite descent, published posthumously in 1670 in Bachet's edition of Diophantus \cite{Fermat,Conrad}. Ruling out square area ($n=1$) also yields the exponent-$4$ case of Fermat's Last Theorem, showing that $x^4+y^4=z^4$ has no solution in positive integers.

\subsection{Gauss's biquadratic residues and coordinate height}
In his two memoirs \emph{Theoria Residuorum Biquadraticorum} (1828 and 1832) \cite{Gauss}, Carl Friedrich Gauss developed the arithmetic of the Gaussian integers $\Z[i]$ to study quartic residues modulo primes $p\equiv1\pmod4$. That arithmetic underlies the split-prime point-count formula on $E_n(\F_p)$ formalized from first principles in Section~4 via quartic characters and Jacobi sums in $\Z[i]$. While classical $2$-descent rules out families of non-congruent numbers (such as primes $p\equiv3\pmod8$), solutions in the congruent classes can have enormous arithmetic height: for instance, $E_{157}(\Q)$ has Mordell--Weil rank $1$ \cite{Cohen}, yet its minimal rational triangle (computed by Zagier) requires dozens of digits in its numerators and denominators.

\subsection{Heegner points, Birch--Swinnerton-Dyer, and Stephens}
The systematic study of congruent numbers with a single odd prime factor developed across work of Heegner \cite{Heegner}, Birch \cite{Birch}, Stephens \cite{Stephens}, and Monsky \cite{Monsky}, as summarized in Remark~1.2 of Tian \cite{Tian}. Meanwhile, Birch and Swinnerton-Dyer \cite{BSD} formulated the conjecture linking the Mordell--Weil rank of an elliptic curve over $\Q$ to the order of vanishing of its $L$-function at $s=1$, using the curves $E_n$ among their primary examples. The classical root-number sign calculation \cite{Stephens,Tian} yields sign $-1$ for every squarefree $n\equiv5,6,7\pmod8$, predicting odd analytic rank and hence, under weak BSD, positive Mordell--Weil rank. (Mathematically, a parity prediction would already suffice, whereas Theorem~\ref{thm:main} explicitly assumes the curve-specific \id{WeakBSD} predicate in \eqref{eq:bsd}.)

\subsection{Tunnell, Gross--Zagier--Kolyvagin--Rubin, and Tian}
Tunnell \cite{Tunnell} used weight-$3/2$ modular forms and Waldspurger's theorem to relate congruence of squarefree $n$ to counts of representations by ternary quadratic forms, obtaining an unconditional non-congruence obstruction and a converse conditional on weak BSD. The present formalization follows the root-number route and does not formalize Tunnell's counting criterion.

Unconditionally, Gross--Zagier \cite{GrossZagier} and Kolyvagin \cite{Kolyvagin} (together with Rubin \cite{Rubin} in the complex-multiplication setting) established rank-$\le1$ cases of BSD for modular elliptic curves over $\Q$. Building on Heegner points and inductive Selmer arguments, Tian \cite{Tian} (Theorem~1.1) proved unconditionally that in each class $5,6,7\pmod8$ and for every $k\ge0$, there exist infinitely many squarefree congruent numbers with $k+1$ \emph{odd} prime divisors (in class $6\pmod8$, an additional even prime factor $2$ is forced); related genus-point results appear in Tian--Yuan--Zhang \cite{TYZ}. Higher odd-rank curves (for example, $E_{1254}(\Q)$ has rank $3$ \cite{Watkins}) lie outside rank-$1$ methods. Theorem~\ref{thm:main} treats every squarefree $n\equiv5,6,7\pmod8$ uniformly under the stated curve-specific \id{WeakBSD} hypothesis.

\section{From positive rank to a triangle}
\begin{proposition}[Algebraic step]\label{prop:triangle}
For $n>0$, positive $\Z$-finrank of $E_n(\Q)$ implies \eqref{eq:area} for some positive rational side lengths.
\end{proposition}

\begin{proof}
Every element of a finite abelian group is killed by a positive integer. Thus a group with positive $\Z$-finrank is infinite. Apart from the point at infinity, at most three points of $E_n$ have to be excluded, namely those with $y=0$ and $x=0,n,-n$. Choose a remaining point $(x,y)$. Since $y^2=x(x^2-n^2)>0$, the numbers
\[
a=\frac{|x^2-n^2|}{|y|},\qquad b=\frac{2n|x|}{|y|},\qquad c=\frac{x^2+n^2}{|y|}
\]
are positive. The curve equation gives $ab/2=n$, and expanding $(x^2-n^2)^2+4n^2x^2=(x^2+n^2)^2$ gives the other equality.
\end{proof}

This is the direction used in \id{congruent\_of\_finrank\_pos}. The construction gives sides from coordinates. The theorem supplies neither an algorithm to find such coordinates nor a bijection of triangles with rational points.

\section{Gaussian coefficients and the Euler factors}
From now on $n$ is positive and squarefree. Write $m=n$ for odd $n$ and $m=n/2$ otherwise. Then $m$ is odd and squarefree. For $z=a+bi\in\Z[i]$ put $N(z)=a^2+b^2$. The use of Gaussian integers reflects the symmetry $(x,y)\mapsto(-x,iy)$ over $\Q(i)$. The formalization works directly with sums over elements.

\subsection{Normalization and multiplicativity}
Call $z$ primary when $a$ is odd, $b$ is even and $a+b\equiv1\pmod4$. For odd norm, $U(z)$ is the unique unit for which $U(z)z$ is primary. Set $U(z)=0$ for even norm. Write $J_m$ for the Jacobi symbol with denominator $m$. In the formula below $\eta(q)=1$ for $q\equiv1\pmod8$ and $\eta(q)=-1$ otherwise.
\[
\chi_n(a,b)=U(z)J_m(N(z))\begin{cases}1& n\text{ odd},\\ \eta(N(z))& n\text{ even}.\end{cases}
\]
We write $\chi_n(z)$ for the same value. The definitions \id{psiN} and \id{heckeCoeff} give
\begin{equation}\label{eq:coeff}
\psi_n(z)=\chi_n(z)z,\qquad A_n(k)=\frac14\sum_{N(z)=k}\psi_n(z)\quad(k\in\mathbb N).
\end{equation}
The weight is completely multiplicative and invariant under multiplication by units. Hence $A_n(k)$ vanishes for even $k$, including $0$, and is the sum over primary representatives for odd $k$. In particular $A_n(1)=1$.

For coprime odd $k_1,k_2$, multiplication gives a bijection from pairs of primary elements of the two norms to primary elements of norm $k_1k_2$. To see surjectivity, set $d=\gcd(z,k_1)$ in $\Z[i]$ and write $z=dw$. Then $N(d)$ divides both $k_1k_2$ and $k_1^2$, hence divides $k_1$. Write $k_1=N(d)h$, so $N(w)=hk_2$. Dividing a B\'ezout identity by $d$ gives $wA+h\overline d B=1$. After multiplication by its conjugate every term on the left is divisible by $h$, including $N(w)N(A)$. Thus $h=1$. Multiplying the two factors by inverse units gives primary factors.

For injectivity, if $z_1z_2=w_1w_2$, the norm of a common divisor of $z_1$ and $w_2$ divides both $k_1$ and $k_2$. Thus $z_1$ divides $w_1$. Equal norms make them associates and primarity makes them equal. Cancellation finishes the argument. With the even case this proves coprime multiplicativity of $A_n$.

\subsection{Point counts at good primes}
For an odd prime $p\nmid n$, let $\lambda$ be the quadratic character on $\F_p$, extended by zero. Counting the point at infinity and the fibers of the $x$-coordinate, then substituting $x=nt$, gives the trace
\[
a_p=p+1-\#E_n(\F_p)=-\lambda(n)\sum_{t\in\F_p}\lambda(t^3-t).
\]
If $p\equiv3\pmod4$, negating $t$ makes the sum its own negative. If $p\equiv1\pmod4$, choose a quartic character $\rho$ with $\rho^2=\lambda$ and $\rho(0)=0$. The Jacobi sum
\[
J=\sum_{u\in\F_p}\rho(u)\lambda(u-1)
\]
has norm $p$ by the Gauss sum product and norm identities. Grouping terms by $u=t^2$ gives $\sum_t\lambda(t^3-t)=2\operatorname{Re}J$. For $S=\F_p\setminus\{0,1\}$ one has
\[
J+p=\sum_{u\in S}(\rho(u)-1)(\lambda(u-1)-1)\in(2+2i)\Z[i].
\]
Thus $\varpi=-J$ is primary and $a_p=2\lambda(n)\operatorname{Re}\varpi$. This constructs a choice of $\varpi$ for the split-prime calculation.

\subsection{Local models, including the prime two}
The local calculation ranges over the height-one primes of the ring of integers of $\Q$. The residue field at the place above $p$ is identified with $\mathbb{Z}/p\mathbb{Z}$. We use additive valuations $v_p(p)=1$, so $v_p(x)=e$ corresponds to the multiplicative value \id{WithZero.exp} of $-e$ for nonzero $x$.

For the given model $\Delta=64n^6$ and $c_4=48n^2$. A change to a minimal model with scale of valuation $e$ lowers their valuations by $12e$ and $4e$, respectively. Minimality and integrality imply $0\le12e\le v_p(\Delta)$. At a good prime $p\nmid 2n$, this forces $e=0$. An integral change of coordinates preserves the count on reduction. For an odd $p\mid n$, or for $p=2$ with odd $n$, we have $v_p(\Delta)=6$, again forcing $e=0$.

For even $n$ at $2$ the original valuations are $12$ and $6$. If $e=1$, the new $c_4$ would have valuation $2$. For any integral model over this valuation ring,
\[
c_4=(a_1^2+4a_2)^2-24b_4.
\]
An odd $a_1$ gives a unit. An even $a_1$ makes the first term divisible by $16$ and the second by $8$. Neither case allows valuation $2$. Hence $e=0$ here as well. At every $p\mid2n$ both invariants have positive valuation on the minimal model, giving additive reduction.

\begin{theorem}[Coefficient identity]\label{thm:euler}
At the place above $p$ the local polynomial is
\[
P_p(X)=\begin{cases}1 & p\mid 2n,\\1-a_pX+pX^2 & p\nmid 2n.\end{cases}
\]
For each $k\in\mathbb{N}$ we have $A_n(k)=E_n.\mathrm{LFunction}(k)$ after coercion to $\C$.
\end{theorem}

\begin{proof}
The local assertion is \id{localPolynomial\_congruentCurve}. We compare the coefficients of $P_p(X)^{-1}$ as formal power series. When $p\mid2n$ all positive powers have coefficient zero. At a good inert prime $A_n(p^{2r})=(-p)^r$ and $A_n(p^{2r+1})=0$ for $r\ge0$. At a good split prime put $\alpha=\psi_n(\varpi)$ and $\beta=\psi_n(\overline\varpi)$. Reciprocity, including the supplementary law for $2$, gives $\chi_n(\varpi)=\chi_n(\overline\varpi)=\lambda(n)$. Hence
\[
\alpha+\beta=a_p,\qquad \alpha\beta=p,\qquad A_n(p^e)=\sum_{j=0}^{e}\alpha^j\beta^{e-j}.
\]
This is precisely the coefficient of $X^e$ in the inverse of $(1-\alpha X)(1-\beta X)$. Coprime multiplicativity and the cases $k=0,1$ give the result by strong induction, as in \id{heckeCoeff\_eq\_LFunction}.
\end{proof}

\section{The sign from finite Fourier transforms}
Put $C_n=2\sqrt{2}\,n$ for odd $n$ and $C_n=2n$ for even $n$. The function \id{thetaN} and its expansion by norm for $t>0$ are
\begin{equation}\label{eq:theta}
\Theta_n(t)=\frac14\sum_{z\in\Z[i]}\psi_n(z)\exp(-\pi N(z)t/C_n)=\sum_{k\ge1}A_n(k)\exp(-\pi kt/C_n).
\end{equation}
Write $e_M(x)=\exp(2\pi i x/M)$ and $M=4m$. The two coordinates of $\chi_n$ are periodic modulo $M$. Define $w(n)=-1$ if $n\bmod8\in\{5,6,7\}$ and $w(n)=1$ otherwise, as in \id{rootSign}.

\begin{theorem}[Theta transformation]\label{thm:theta}
For every positive squarefree $n$ and every real $t>0$ one has
\[
\Theta_n(1/t)=w(n)t^2\Theta_n(t).
\]
\end{theorem}

\begin{proof}
For odd primes, completing the square in a quadratic Gauss sum yields a two-dimensional transform. The Chinese remainder theorem extends it to odd squarefree $m$ and integral $u,v$ as follows.
\[
\sum_{a,b\bmod m}J_m(a^2+b^2)e_m(au+bv)=mJ_m(u^2+v^2).
\]
Both transforms for the part at $2$ are sums over $4$ residues per coordinate. The dependence of $\eta$ on norms modulo $8$ is compatible with this period because adding $4$ to either coordinate preserves the norm modulo $8$. Put
\[
D_n(u,v)=\sum_{r,s\bmod M}\chi_n(r,s)e_M(ru+sv).
\]
Combining the two parts in \id{DFT2D\_Full} gives
\[
D_{2m}(u,v)=4im\,w(2m)\chi_{2m}(u,v),
\]
\[
D_m(u,v)=\begin{cases}4m(1+i)w(m)\chi_m((u+v)/2,(v-u)/2)& u+v\text{ even},\\0&u+v\text{ odd}.\end{cases}
\]
For $\delta=t/C_n$, apply weighted Poisson summation to each coset modulo $M$. Mathlib's Jacobi theta transformation and its derivative give the one-dimensional identities used in \id{poisson2D\_coset}. Summing over the cosets gives
\[
\Theta_n(t)=\frac{-i}{4M^3\delta^2}\sum_{u,v\in\Z}(u+iv)D_n(u,v)\exp\left(-\frac{\pi(u^2+v^2)}{M^2\delta}\right).
\]
For even $n$, $C_n=M$. For odd $n$, $C_n^2=M^2/2$ and the substitution $(u,v)=(a-b,a+b)$ parametrizes exactly the even-sum sublattice. It gives $u+iv=(1+i)(a+ib)$ and $u^2+v^2=2(a^2+b^2)$. In either case substitution yields $\Theta_n(t)=w(n)t^{-2}\Theta_n(1/t)$. Now use $w(n)^2=1$.
\end{proof}

\section{The two half-planes and the order at one}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
The coefficient bound $|A_n(k)|\le(2k+1)^2k$ gives a summable majorant in \eqref{eq:theta} on each interval $t\ge t_0>0$. This proves continuity and local integrability. For $k,t\ge1$, the inequality $2kt\ge k+t$ separates off an exponential in $t$. In particular $\Theta_n(t)=O(t^r)$ at infinity for every real $r$.

By Theorem~\ref{thm:theta} these facts define a \id{WeakFEPair} of weight $2$ with both functions equal to $\Theta_n$ and both constant terms zero. The latter condition gives \id{IsStrongFEPair}. Its completed Mellin transform $\Lambda_n$ is entire and satisfies
\begin{equation}\label{eq:fe}
\Lambda_n(2-s)=w(n)\Lambda_n(s).
\end{equation}
The residue assumption gives $w(n)=-1$. Setting $s=1$ in \eqref{eq:fe} forces $\Lambda_n(1)=0$.

For $k\ge1$ the bound is at most $9k^3$. Thus for $\operatorname{Re}s>4$ the absolute convergence needed for \id{hasSum\_mellin} follows by comparison with $\sum_{k\ge1}k^{3-\operatorname{Re}s}$. Theorem~\ref{thm:euler} gives
\begin{equation}\label{eq:mellin}
\Lambda_n(s)=(C_n/\pi)^s\Gamma(s)E_n.\mathrm{LSeries}(s)\qquad(\operatorname{Re}s>4).
\end{equation}
This is the lemma $\Lambda$\id{\_eq\_LSeries}. Define
\[
F_n(s)=(\pi/C_n)^s\Gamma(s)^{-1}\Lambda_n(s).
\]
The reciprocal gamma function is entire, so $F_n$ is entire and $F_n(1)=0$. By \eqref{eq:mellin} this function agrees with the series for $\operatorname{Re}s>4$. The proof also bounds $|F_n(20)-1|$ by $(9/2^{15})\sum_{k\ge2}k^{-2}\le9/2^{15}<1$, using $1/k^2\le1/(k-1)-1/k$. This extra nonvanishing estimate is unnecessary for the subsequent comparison.

Let $L$ witness \eqref{eq:bsd}. Its agreement with the series for $\operatorname{Re}s>3/2$ gives $L=F_n$ on the common half-plane $\operatorname{Re}s>4$. Hence $L-F_n$ has order $+\infty$ at $20$. The identity theorem for meromorphic functions on the connected plane gives the same order for the difference at $1$. Thus the functions agree in a punctured neighborhood of $1$. Equality there suffices for
\[
\ord_1 L=\ord_1 F_n>0.
\]
The inequality follows from analyticity and vanishing of $F_n$ at $1$. No value of the arbitrary representative $L$ at $1$ is needed. The rank equality in \eqref{eq:bsd} now gives positive finrank, and Proposition~\ref{prop:triangle} supplies the triangle.
\end{proof}

The proof does not establish agreement of $F_n$ with the series throughout $\operatorname{Re}s>3/2$. In particular the local construction of $F_n$ by itself does not supply the continuation predicate used in \eqref{eq:bsd}. The two half-planes need only overlap.

\section{Source and verification record}
The development uses Lean \id{v4.34.1} and Mathlib revision \id{d13f23b7}, and is publicly archived at \href{https://github.com/jacobalansussman/congruent-numbers-lean}{\id{jacobalansussman/congruent-numbers-lean}}. Table~\ref{tab:modules} gives the inventory of the reviewed snapshot, counting blank lines and comments. The last row above the total is the root import. The other modules are under \id{CongruentNumbers/}.

\begin{table}[htbp]
\centering
\small
\setlength{\tabcolsep}{5pt}
\renewcommand{\arraystretch}{1.07}
\begin{tabular}{@{}lr>{\raggedright\arraybackslash}p{0.55\linewidth}@{}}
\toprule
\textbf{Module} & \textbf{Lines} & \textbf{Role} \\
\midrule
\id{Basic} & 57 & Triangle, curve and BSD definitions \\
\id{Algebraic} & 132 & Positive finrank implies congruence \\
\id{GaussSum2D} & 387 & Quadratic Gauss sums at odd primes \\
\id{DFT2D} & 321 & Unit normalization and transforms modulo four \\
\id{DFT2D\_Full} & 406 & Composite moduli and both parity cases \\
\id{PoissonTheta} & 188 & Theta series and one-dimensional identities \\
\id{ThetaFuncEq} & 257 & Weighted Poisson summation on cosets \\
\id{ThetaGlobalFE} & 411 & Global theta transformation \\
\id{HeckePointCount} & 203 & Point counts, twists and inert primes \\
\id{QuarticPointCount} & 222 & Quartic character and Gauss sum norms \\
\id{QuarticJacobi} & 365 & Jacobi sum and split-prime trace \\
\id{HeckeCoeff} & 274 & Gaussian weight and unit invariance \\
\id{HeckeDirichlet} & 450 & Coefficients, coprime products and growth \\
\id{HeckePrimePowers} & 371 & Prime powers and quadratic reciprocity \\
\id{LocalReduction} & 486 & Minimal models and local polynomials \\
\id{EulerMatch} & 346 & Prime powers and global coefficient equality \\
\id{MellinMain} & 456 & Mellin transform, order transfer and theorem \\
\id{CongruentNumbers} & 12 & Root import of the proof development \\
\midrule
\textbf{Total} & \textbf{5,344} & 18 Lean source files \\
\bottomrule
\end{tabular}
\caption{Lean modules in the reviewed source snapshot.}
\label{tab:modules}
\end{table}

\clearpage
\subsection{What the checks establish}
The author's Colab run compiled these 18 modules with \id{-DautoImplicit=false} and \id{-DwarningAsError=true}. The source scan reported no proof placeholders or custom axioms. For the main theorem, \id{\#print axioms} returned \id{propext}, \id{Classical.choice} and \id{Quot.sound}. The command \id{leanchecker -{}-verbose -{}-fresh CongruentNumbers} exited with status zero. The BSD assumption is a theorem argument and therefore does not appear in the axiom list.

The author reports a byte-for-byte match for the \id{WeakBSD} definition with the challenge interface in \id{openai/math} at \id{25d68c07} \cite{Interface}. This comparison concerns a definition. The development has not been compiled together with an unconditional proof of that assertion. The formal conclusion here remains Theorem~\ref{thm:main} with all its hypotheses.

\end{document}